\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\so}{\widetilde O}
\newcommand{\ccv}{\textup{CCV}}
\newcommand{\pa}{\mathrm{pa}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ip}[2]{\langle #1,#2\rangle_*}
\newcommand{\slotmax}{\mathcal M}
\begin{document}
\hypersetup{
  pdftitle={Cube-Root Depth and Space for Comparator Circuit Value},
  pdfauthor={Tianbao Zhou, Lutong Zou, Kairui Yang, Zihan Wang, Xu Miao, Tong Yang},
  pdfsubject={Uniform Boolean circuits and deterministic space for comparator networks},
  pdfkeywords={comparator circuit value, parallel complexity, space complexity, lattices}
}
\begin{center}
{\LARGE\bfseries Cube-Root Depth and Space for\\[3pt] Comparator Circuit Value\par}
\vspace{12pt}
{\large
\href{https://orcid.org/0009-0003-8457-0296}{Tianbao Zhou}$^{1}$\quad
\href{https://orcid.org/0009-0006-5738-5345}{Lutong Zou}$^{2}$\quad
\href{https://orcid.org/0009-0005-6853-9998}{Kairui Yang}$^{1}$\par
\href{mailto:wangzihan263@mails.ucas.ac.cn}{Zihan Wang}$^{3}$\quad
\href{mailto:miaoxu@zetyun.com}{Xu Miao}$^{4}$\quad
\href{https://orcid.org/0000-0003-2402-5854}{Tong Yang}$^{1,*}$\par}
\vspace{5pt}
{\small\itshape The first three authors share equal authorship.\par}
\vspace{5pt}
{\small $^{1}$Peking University\qquad $^{2}$Harvard University\par
$^{3}$University of Chinese Academy of Sciences\qquad $^{4}$DataCanvas Inc.\par
$^{*}$Corresponding author: \href{mailto:yangtong@pku.edu.cn}{\texttt{yangtong@pku.edu.cn}}\par}
\vspace{6pt}
{\small December 14, 2026\par}
\end{center}
\begingroup\renewcommand{\thefootnote}{}%
\footnotemark\footnotetext{The mathematical arguments and manuscript were generated using OpenAI GPT (Codex).
A human has checked and understood parts of this work. A full human mathematical review is pending. This preprint is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International}.}
\endgroup
\begin{abstract}
We give a deterministic algorithm for the comparator circuit value problem.
For a network of at most $s$ Boolean comparisons in an explicit description of
length $L$, all port values can be computed by logspace-uniform Boolean
circuits of polynomial size, fan-in two and depth
$O((1+s^{1/3})\log^3(L+2))$. A specified value can be computed in the
same asymptotic number of work bits. As an application, a prescribed
round-robin allocation of $m$ goods from explicit rankings takes
$O((1+m^{2/3})\log^3(m+2))$ bit depth for at most $m$ agents. The construction first represents a
comparison by positive arithmetic. An estimate on the largest partial
sums of logarithmic losses over the entire history bounds the scale needed
to recover the Boolean answers. We also treat comparisons in the lattice
of height two with $N$ atoms, including operations that pack two bits into
a lattice element and split it along an arbitrary atom. A four-variable
product inequality gives depth $O((1+P^{1/3})\log^4(P+N+2))$ for
$P$ records, with size polynomial in $P+N$.
For this extension we evaluate positive definite matrix expressions by
continuation with frozen local errors and exact truncated series. The bit
circuits use only $N$ rational coordinates per matrix. For both
representations we exhibit networks with a fixed designated output that
require a logarithmic scale of cube-root order. This is a limitation of the representations, not a general lower bound.
In both models an intermediate port can feed at most one later input.
\end{abstract}
\section{The problem and the bounds}\label{sec:model}

In a Boolean comparator circuit, a comparison replaces the two bits on
two distinct wires by their minimum and maximum, in a specified order.
The comparator circuit value problem asks for one designated output on a
given assignment; see Cook, Filmus and L\^e
\cite[Section 2.4, Definition 2.1, pp.~5--6]{CFL}. A record $(i,i)$ in the
convention of that reference is a no-operation and is ignored, not a
comparison consuming one port twice. The sequence of comparisons need
not sort the inputs. We allow negations, rearrangement of wires,
discarding a wire, and loading fresh constants or external input bits at
any time. Many loads may refer to the same read-only input bit. A query
may also name a wire just after any particular step.

The restriction on reuse is best stated in terms of ports. Each load or
operation produces new output ports. Each port can supply at most one
subsequent input occurrence. We may report all polynomially many distinct ports in the explicit
description simultaneously. Observations cannot feed back into the
network. Repeated queries can be answered by recomputation. Thus passing an old bit through
unchanged \emph{and} using it in a second operation is not an innocuous
read. The output circuit computing the answer is an ordinary Boolean
circuit and has no such restriction.

\begin{theorem}[Boolean comparisons]\label{th:boolean}
For an explicit network of description length at most $L$ with at most
$s\le L$ nontrivial Boolean comparisons, there are logspace-uniform Boolean circuits of
fan-in at most two, size $(L+2)^{O(1)}$ and depth
\[
                 O\big((1+s^{1/3})\log^3(L+2)\big)
\]
that compute all port values. A deterministic multitape Turing machine
with read-only input can compute a specified value in that many work bits.
In particular, for ordinary \ccv{} the depth and space are $\so(L^{1/3})$.
\end{theorem}

Here and below logarithms without subscripts are natural, and $\so$ hides
only polylogarithmic factors in the description bound. Space refers to
peak workspace, not the length of a transcript; the space algorithm need
not run in polynomial time.

\paragraph{Lattice operations.}
Write $\mathcal L_N$ for the lattice with bottom $\bot$, top $\top$,
and $N\ge3$ incomparable atoms $1,\ldots,N$. Two distinct atoms have meet
$\bot$ and join $\top$. For example, the subspaces of a two-dimensional
vector space over a field of $q$ elements give $\mathcal L_{q+1}$: its
$q^2-1$ nonzero vectors partition into lines of $q-1$ nonzero vectors each.
We call a wire of type $\mathcal L_N$ a plane wire. Besides Boolean wires
and their operations, we allow the following:
\begin{itemize}
\item Load a plane value, discard it, permute its atoms while fixing
      $\bot,\top$, or exchange $\bot$ and $\top$ while fixing the atoms
      (duality). The last two operations may be composed.
\item Compare two plane wires, producing their meet and join.
\item For distinct $i,j$, pack two bits $(b,c)$ by taking the join of
      atom $i$ if $b=1$ and atom $j$ if $c=1$, with empty join $\bot$.
\item Split a plane value $U$ along atom $i$ into the two bits
      $([i\le U],[U\not\le i])$, where brackets denote truth values.
\end{itemize}
Splitting along $i$ inverts packing along $(i,j)$ on the four possible
inputs. No promise relates the direction of a split to any earlier pack.
There is one common atom set, and the same consumption rule applies to
both types of wires.

\begin{theorem}[Mixed networks]\label{th:mixed}
For at most $P$ records, including sources and operations, with an explicit
atom set of size $N$, all port values are computable by logspace-uniform
Boolean circuits of fan-in at most two, size $(P+N+2)^{O(1)}$ and depth
\[
                O\big((1+P^{1/3})\log^4(P+N+2)\big).
\]
The same bound holds for deterministic work bits for a specified output.
The size bound is polynomial in $N$, not necessarily in $\log N$.
\end{theorem}

\paragraph{Encoding and uniformity.}
We use topologically ordered records with boundedly many input and output
ports, referring to earlier ports by index. A record contains its type,
the relevant labels or an explicit permutation table, and, at a source,
its value. Load values count toward the description length. Equivalently,
loads may address a read-only table of polynomially bounded length, with
the bit index checked against the table size. Wire permutations can be absorbed in the indices. With a list
of pair comparisons on named wires, a predecessor is found by locating
the last earlier use of the wire, or its initialization if there was none.
We detail this conversion in Section~\ref{sec:uniformity}. All statements
allow padding by unused records. Bounds on the numbers of records,
comparisons and atoms are size parameters, not numerical advice about
the assignment. They can be given in unary to the circuit generator.
In particular $s\le L$ is a capacity fixed before the description
is read, not a count on which the circuit adaptively bases its depth.
The network description itself can be an input to the circuit. For the
usual single length parameter one may take all relevant bounds at most
the input length. External routines generating a succinct instance have
separate costs.

\paragraph{Outline.}
To represent a bit we start a positive real quantity at $R$ or $R^{-1}$.
A large value should remain large if its bit is true, and a small value
should remain small if its bit is false. The loss in these guarantees
can increase at a comparison. Its logarithm has a bounded increase in
total squared magnitude, which alone would suggest a square-root bound.
The extra observation is that the sum of the $k$ largest logarithms can
grow appreciably only when there is little separation at rank $k$.
We first prove the resulting cube-root bound independently of the
numerical representation. The Boolean case then needs just a two-entry
calculation and a scalar series algorithm. The lattice case requires two
losses per wire and inequalities for \emph{all} leading products of up to
four entries. Finally we show how to perform the matrix computation at
bit level without traversing the network sequentially at each scale.
Section~\ref{sec:example} shows that the cube-root order of $\log R$ is
necessary for these representations with their specified readouts.

\subsection{Related work}\label{sec:related}

\paragraph{Evaluating a prescribed network.}
Mayr and Subramanian \cite[report, Theorem~7]{MS92} evaluate circuits
over scatter-free Boolean bases in $\so(\sqrt{m})$ PRAM time with
polynomially many processors, where $m$ counts edges. At each gate,
fixing any subset of the inputs must leave at most as many nonconstant
outputs as free inputs. Comparators satisfy this condition. On $w$ wires with
$s$ comparisons and no other gates, counting wire segments from the
inputs through to the outputs gives $m=w+2s$. Theorem~\ref{th:boolean}
charges only $s$ outside logarithms and bounds fan-in-two bit depth.
The trace of Cook, L\^e and Ye \cite[eq.~(3.1)]{CLY11} records the
value on every wire after each gate; in our output, all entries for an
unchanged wire refer to its last port.

Cook, Filmus and L\^e \cite[Theorem~3.8]{CFL} characterize CC both by
uniform polynomial-size annotated comparator circuits and by
$\mathrm{AC}^0$ many-one reductions to \ccv. After a reduction the
parameters $s,L$ belong to the \emph{resulting} instance. Even a
constant-depth reduction can increase $s$ polynomially. A direct
example of the port model comes from MaxSAT. The comparison rule of
\cite[Section~3]{BLL26} replaces two soft formula occurrences by their
conjunction and disjunction, preserving the number of false formulas on
each assignment. Given the initial truth values, we can evaluate a
sequence of these steps. This does not find a MaxSAT proof.

\paragraph{What can be copied?}
G\'al and Robere \cite{GR20} show that computing element distinctness
on $n$ bits by comparators requires $\Omega((n/\log n)^{3/2})$ wires
even with negated input literals. Yet for many copies of the answer on
the \emph{same} input, Robere and Zuiddam \cite{RZ21} bound the limiting
number of input literals per copy by $O(n)$ for every Boolean function.
This amortization does not give a gate that copies a live port. Neither
bound concerns the depth of an unrestricted circuit evaluating \ccv.
Likewise, Proposition~\ref{prop:pressure} below concerns the scale of
two particular numerical encodings, not the complexity of \ccv.

Sorting imposes a different requirement on the network. For example,
\cite[Theorem~2]{DKP24} constructs sorting networks of depth at most
$(2+o(1))(\log_k n)^2$ with $k$-way sorters when
$\log k=\omega(\log\log n)$. A prefix need not sort to be useful:
Pang \cite[Lemmas~2.4 and~2.6]{Pang26} tracks a marked key in Shellsort
by running a prefix on threshold bits twice, with opposite settings of
the marked bit.
Monotonicity and conservation of the number of ones force exactly one
output to change. The two runs share external variables, not intermediate
ports. Pang uses the pseudorandom generator of Cavalar and Lu
\cite[Theorem~16]{CL22} for circuits of bounded wire count to estimate
event probabilities. We seek the exact output on a given assignment.

\paragraph{The choice of lattice.}
Komarath, Sarma and Sunil \cite[Theorems~4 and~5]{KSS18} obtain CC
over every fixed nontrivial finite distributive lattice by representing
meet and join as intersection and union. They obtain P over \emph{some}
fixed partition lattice by constructing a copying operation. Their
construction does not apply to every nondistributive lattice. Already on
$\mathcal L_3$ a sorting identity fails: for three distinct atoms the
meet of the pairwise joins is $\top$, whereas the insertion recurrence
returns the last atom \cite[Proposition~2]{Gerlach13}.
Theorem~\ref{th:mixed} evaluates the actual gates, including pack and
split, with $N$ part of the explicit description. Its no-copy property
uses the cover distance, as shown in Section~\ref{sec:uniformity}.
This evaluation bound does not decide whether the fixed lattice
$M_3=\mathcal L_3$ captures all of P, a question in \cite[Section~8]{KSS18}.

\paragraph{Greedy matching and edge order.}
In the bipartite construction of \cite[Section~5.2]{CFL}, a left bit
indicates a free vertex and a right bit an occupied one. Sending the
minimum left at each edge changes exactly the pair $(1,0)$ to $(0,1)$.
Observing the changes therefore recovers the entire greedy matching in
the specified order. For fixed capacity $b$, the bipartite step of
\cite[Lemma~10]{HH26} uses a transfer and two sweeps of $b-1$
comparisons per edge in its proof of CC-completeness for ordered greedy
$b$-matching. On capacitated hypergraphs the batch votes of
\cite{BGRS26} also reproduce the prescribed greedy answer, but their
linear expected work bound averages over random priorities.

The order matters even on ordinary graphs. With a uniform random order
of $e$ edges on $n$ vertices, parallel greedy matching takes
$O(\log^2 e)$ rounds with high probability \cite{BFS12}, sharpened to
$O(\log n)$ by the line graph analysis of \cite{FN19}. On the line
graph, even the nesting depth of recursive membership queries is
$O(\log e)$ with high probability \cite{MS26}. Neither measure gives
worst-case bit depth for an input order. If \emph{any} maximal matching
will do, the deterministic work bound at polylogarithmic depth drops
from $O((n+e)\operatorname{poly}(\log\log n))$ \cite{GG25} to $O(n+e)$
\cite{GJ26} in a representation linking the two incidences of each edge.

\paragraph{Stable matching and round robin.}
Deferred acceptance gives a stable assignment optimal for the proposing
side \cite{GS62}. Feder, Megiddo and Plotkin \cite[Theorems~4.7 and~6.3]{FMP00}
use a parallel interior-point method for nonexpansive networks and find
a stable matching, when one exists, in $O(\sqrt q\log^3 q)$ CRCW PRAM
time for total preference-list length $q$. Distributed round bounds
address other constraints. With common scores on one side, the exact
CONGEST algorithm of \cite{HR25} depends on the number of score levels
and the degrees. With shared randomness, \cite{CC26ASM} takes constant
rounds for fixed $0<\varepsilon\le1/2$ but permits up to
$\varepsilon |E|$ blocking pairs in expectation.

With strict preferences and no initial endowments, letting each agent
in turn take its first available house gives a Pareto-optimal allocation
\cite{ZG19}. Bipartite greedy matching in left-vertex order, scanning
each vertex's neighbors in order, can be encoded by successive row minima with column
deletion, using dummy columns between neighbors and nonneighbors
\cite[Lemma~2]{BDGHJL25}. Garg and Psomas \cite[Theorem~5.1]{GP25}
study hardness for fixed-order round robin using a construction that
skips zero-valued goods. We do not assume that skipping and completing
the rankings give the same allocation. For the membership direction,
Gowda et al.\ \cite[Section~6]{GHHK26} reduce round robin to stable
matching: the goods rank copies of agents in turn order, forcing each
successive choice. For additive valuations and a constant number of
agents their NC algorithm reproduces round robin; their randomized
algorithm for finding an allocation envy-free up to one good need not do so
\cite[Theorems~1.2 and~1.4]{GHHK26}.

With $m$ goods the complete two-sided turn instance has $q=2m^2$, so
the bound of \cite{FMP00} becomes $\so(m)$. Instead, given strict rankings of all $m$
goods by $n\le m$ agents, use one left wire per turn and one right wire
per good. Scan each turn's $m$ edges in its agent's order. Only the
first remaining good changes its bit. The $m$ turns, including any
partial final round, thus use $s=m^2$ comparisons. Parallel table
lookups supply the wire names in a description of length
$O(m^2\log(m+2))$. Reading the changes as above, Theorem~\ref{th:boolean}
gives deterministic bit depth $\so(m^{2/3})$ for this prescribed
allocation. The $\Omega(nm+m\log m)$ lower bound for $m\ge n\ge2$
in \cite{LMSS25} counts preference queries, not depth given the rankings.

\paragraph{Application to fair division.}
For nonnegative additive valuations, the same construction gives an
allocation that is envy-free up to one good, the objective discussed
in \cite[Section~7]{GHHK26}. Break ties by good index, and include
zero-valued goods at the end of each ranking. For two agents
$i,j$ with $i$ earlier in the cyclic order, $i$ weakly prefers its
$k$th pick to $j$'s $k$th pick whenever the latter exists. Conversely,
$j$ weakly prefers its $k$th pick to $i$'s $(k+1)$st whenever the latter
exists. In both cases the compared good was still available when the
agent chose. Summing proves the claim, dropping $i$'s first good in the
second comparison. If $n>m$, only the first $m$ agents take a turn and
each bundle has at most one good. For binary integer valuations, all
rankings can first be obtained in polylogarithmic depth in the input
length by comparing all pairs and counting predecessors. With explicit
rankings, the work is polynomial and the bit depth is
$O((1+m^{2/3})\log^3(m+2))$ for $1\le n\le m$. This argument uses the
common turn order on the goods' side; it gives no such bound for
unrestricted stable matching.

To translate this depth to a binary fork-join model, first generate the
wiring in parallel. For each gate and each bit of its description,
enumerate the polynomially many configurations of the logspace generator
of Section~\ref{sec:uniformity} on the corresponding query. Make the
halting configurations absorbing, recording the answer bit. Doubling
the successor map for logarithmically many rounds recovers every answer
in polylogarithmic depth and polynomial work. For $S$ gates and a depth
bound $D$, hold the input gates fixed and update all other gates from
the preceding buffer for $D$ rounds. After $t$ rounds all gates of depth
at most $t$ are correct. A balanced binary fork tree per round gives
$O(SD)$ work and $O(D\log(S+2))$ depth for this evaluation, with a
separate output cell per gate.

\paragraph{From time and depth to space.}
For a deterministic multitape machine running in time $T\ge n$, the
block simulation of Hopcroft, Paul and Valiant \cite{HPV77} uses
$O(T/\log T)$ space. Williams \cite{Williams} obtains
$O(\sqrt{T\log T})$ by applying the tree evaluator of Cook and Mertz
\cite{CookMertz24} to implicit trees. Grouping levels \cite{Goldreich25}
reduces height at the cost of larger arity. The $O(\sqrt T)$ bound on
\emph{free} space in \cite{HPR26} also allows a writable catalytic tape
of $2^{O(T^\epsilon)}$ bits for fixed $\epsilon>0$; its contents must be
restored. For one writable tape with a single head on that tape,
\cite{OneTape26} gives $\so(T^{2/5})$ space with a supplied binary cap
and polylogarithmic-space access to initial symbols. A change of machine
can change $T$.

For arbitrary circuits with $g$ binary Boolean gates and at most $g$
inputs, Shalunov \cite{Shalunov26} obtains $O(\sqrt{g\log g})$ space by
direct reduction to tree evaluation. Here the restriction on reuse lets
us first bound the depth of an ordinary polynomial-size bit circuit.
Borodin's path replay argument \cite[p.~738]{Borodin77} then recovers
gate addresses without storing one per stack frame. This can cost
recomputation time. Corollary~\ref{cor:history} also charges for the
information needed to describe and verify a machine history.

\paragraph{Positive matrices and the two outputs.}
For positive semidefinite matrices the range of the parallel sum
$A:B=A(A+B)^+B$ is the intersection of the two ranges \cite{AD68};
the superscript $+$ denotes the Moore--Penrose inverse. In contrast,
the range of the certificate $(C^++E^+)^+$ in \eqref{eq:plus} is the
span of the ranges of $C$ and $E$. For positive definite inputs the arithmetic and
harmonic means $(A+B)/2$ and $2(A:B)$ preserve the geometric mean of
the pair \cite{NO26}. Reciprocal scaling gives the same invariant for
the raw pair $A+B,A:B$, which nevertheless takes $I,I$ to $2I,I/2$.
To fix the identity at scale one, \eqref{eq:correct} replaces a raw
output $H$ by $(H+I/R):(R L_{\rm c}^{-1})$. The perturbation formula in
\cite[eq.~(3.9)]{LSX18} measures the effect of $I/R$ with the other
argument fixed. We need simultaneous bounds on the result and its inverse.

The projections in Section~\ref{sec:planes} give an equi-isoclinic tight
fusion frame in the terminology of \cite{FGI25}: they sum to $NI/2$
and $P_iP_jP_i=(1-\sigma)P_i$ for $i\ne j$. For two full certificates
$C,E$, the two spectral branches of a spin factor \cite{Yam26} make
$E-tC$ singular precisely at the roots of the quadratic $d_{E-tC}$.
Thus $C^{-1}E$ has at most two distinct eigenvalues. Interpolating the
function $t/(1+t)$ at these points \cite{DFM26} puts $C:E$ in the
span of $C,E$ without commutation. Equation~\eqref{eq:twofull} gives the
coefficients needed to control both outputs.

\paragraph{Leading products and historical maxima.}
For the harmonic mean, weak log-majorization bounds leading eigenvalue
products by pairing the ordered input spectra \cite{Tom26}. Our slots
are not eigenvalues: even $I$ has slots $1,\sigma$ in \eqref{eq:ab}.
Nor does \eqref{eq:prod} compare all elementary symmetric sums as required
by the squared-logarithm inequality of \cite{Sra17}. The allowed update
$(1,1)\mapsto(2,1/2)$ increases the sum. Within a step we merge two
sorted lists by maximizing over their contributions to each prefix, as
in \cite[eqs.~(32)--(33)]{SJDC26}. For a family of probability
vectors, the majorization join uses the least
concave majorant of their prefix maxima \cite{BBHFS19}.
Lemma~\ref{lem:peaks} keeps the maxima themselves, even when totals
differ. Wherever a maximum increases, the current list agrees with it
at that rank, giving the gap bound in \eqref{eq:contact}.

\paragraph{Continuation and bit arithmetic.}
Continuation for determinant approximation \cite{BEM19} transports
derivatives of a logarithm along a path avoiding zeros. We instead freeze
each equation's local error over a disk. The Cayley identity in
\cite[Lemma~4.11(ii)]{AEMN26} gives a contraction for an accretive
matrix without assuming normality. Equation~\eqref{eq:ball} tracks a
strict radius $q<1$. Normalizing by the exact old values makes each
linear row unital and completely positive, hence contractive at all
matrix levels \cite{ADMPR24}. Ordinary norm contraction suffices to
preserve our ball before the residual is added.

Near a simple root, scalar Newton iteration doubles the number of
correct series coefficients \cite{KT}. For proper polynomial systems,
multivariate lifting gives small arithmetic circuits representing
approximants \cite{BCNSW23}. The resultant construction in
\cite[Lemma~5.11]{AGS26} computes root approximants in constant
arithmetic depth with a size exponent depending on the number of
variables. We require explicit coefficient bits and a fixed polynomial
size bound. Finite geometric expansions also occur in shallow arithmetic
circuits for power sums of roots \cite{AW25}. For our matrix series,
eliminating the constant linear part first makes the remaining derivative
nilpotent modulo the truncation order. At bit level, linear-size adders
of logarithmic depth \cite{BS24} and uniform constant-depth threshold
circuits for division and iterated multiplication \cite{HAB02} are
available. Section~\ref{sec:uniformity} uses separate balanced trees for
the carries and an explicit quotient correction to exhibit fan-in-two,
logspace-uniform circuits directly.

\section{A cube-root bound for evolving lists}\label{sec:peaks}

A \emph{slot} is a positive number used in the analysis. Neither the
slots nor their order will be computed by the algorithm. For a list $x$
let $\slotmax_j(x)$ be the product of its $j$ largest entries, and let
$e_j(x)$ be the sum of all products of $j$ entries with distinct indices.
Both expressions are one at $j=0$.

\begin{lemma}[Historical partial sums]\label{lem:peaks}
Start with any finite number of slots of values at most two. There are at
most $n$ steps. A step selects $1\le d\le4$ entries $x$ and replaces them by
$d$ entries in two stages. The ideal outputs $y$ satisfy
\begin{equation}\label{eq:prod}
  \slotmax_j(y)\le e_j(x)\quad(1\le j<d),\qquad
  \slotmax_d(y)=\slotmax_d(x).
\end{equation}
Each ideal output may then be increased by at most two. Permutations,
new slots of value at most two and discards are unrestricted. Every slot
at every time satisfies
\begin{equation}\label{eq:peakbound}
    x\le (n+2)^3\exp(256n^{1/3}).
\end{equation}
In particular, a sufficient integer scale parameter is
\begin{equation}\label{eq:params}
   h=4096\lceil(n+1)^{1/3}\rceil,\qquad 4x\le 2^{-16}(9/8)^h.
\end{equation}
\end{lemma}

\begin{proof}
Assume $n\ge1$, the other case being immediate. Preallocate future slots
and keep discarded ones idle. Put $K=(n+2)^3$, $T_0=\log K$,
$\eta=2/K$, and $p(a)=(a-T_0)_+$. We track the decreasing rearrangement
$z$ of the truncated logarithms $p(\log x)$, initially all zero. Pad by
as many extra zeros as needed. For any such vector write
$F_i(z)=\sum_{j\le i}z_j$ and $g_i(z)=z_i-z_{i+1}$, with $F_0=0$.

\paragraph{A dominating list for a single step.}
Write $u_i,v_i$ for the \emph{untruncated} logarithms of the selected
entries and of the ideal outputs, respectively, each in decreasing order.
Put $c_0=c_d=0$ and, for $1\le j<d$, put
\[
             t_j=u_j-u_{j+1},\qquad c_j=\log(1+5\exp(-t_j)).
\]
Dividing $e_j(x)$ by its largest term, each of the at most five other
terms has ratio at most $\exp(-t_j)$. Hence
\begin{equation}\label{eq:gaps}
   \sum_{i=1}^j(v_i-u_i)\le c_j\quad(1\le j\le d).
\end{equation}
Define $w_i=u_i+c_i-c_{i-1}$. Every prefix sum of $w$ dominates those
of both $u$ and $v$, even before sorting $w$. This domination survives
sorting and truncation: for a decreasing list $a$ the sum of the largest
$r$ terms $p(a_i)$ is $\max_{0\le j\le r}(\sum_{i\le j}a_i-jT_0)$.
Moreover $x\mapsto p(\log x)$ is $1/K$-Lipschitz. Form an auxiliary
list $\tilde z$ by replacing the selected entries $p(u_i)$ by
$p(w_i)+\eta$ and sorting the entire list. Its partial sums dominate
those of both the old and the actual new list: maximize over the number
of selected entries included in a partial sum. In particular
\[
                    \Delta_i=F_i(\tilde z)-F_i(z)\ge0.
\]
The next step always starts at the \emph{actual} new list.

\paragraph{Two local estimates.}
Each paired entry moves by at most $\log6+\eta<2$, so each sorted rank
moves by less than two as well, by counting entries above a threshold.
The maximum truncated logarithm, including auxiliary lists, is at most
$2n$. For $f(a)=p(a)^2$ the derivative is $2$-Lipschitz, so
$f(a+b)\le f(a)+bf'(a)+b^2$. Summation by parts gives
\begin{align*}
 \norm{\tilde z}_2^2-\norm z_2^2
 &\le\sum_{j<d} c_j\big(f'(u_j)-f'(u_{j+1})\big)
       +\sum_{j=1}^d(c_j-c_{j-1})^2+4dn\eta\\
 &\le 30/\mathrm e+16+32n/K<30.
\end{align*}
Here $c_j\le5e^{-t_j}$, $t e^{-t}\le1/\mathrm e$ for $t\ge0$, and
$(b+\eta)^2-b^2\le2\eta(b+\eta)$ for $b\ge0$. Domination of partial
sums between nonnegative decreasing lists implies domination of sums of
squares: maximize the partial sum minus its length times $t$ to compare
$\sum_i(z_i-t)_+$, then integrate over $t\ge0$. Thus every actual and
auxiliary list has squared norm at most $30n$.

We claim a stronger, gap-weighted estimate at every step. Write
$g_i=g_i(z)$ and $\tilde g_i=g_i(\tilde z)$. Then
\begin{equation}\label{eq:cubic}
                       \sum_i\tilde g_i^3\Delta_i\le16^3.
\end{equation}
Indeed, with zeros at the end, summation by parts gives the exact identity
\[
   \sum_i(g_i+\tilde g_i)\Delta_i
     =\sum_i(z_i+\tilde z_i)(\tilde z_i-z_i)
     =\norm{\tilde z}_2^2-\norm z_2^2\le30.
\]
For $g_i\le4$ we have $\tilde g_i\le8$, so these indices contribute at
most $64\cdot30$ to \eqref{eq:cubic}. For $g_i>4$ the membership of the
first $i$ positions cannot change under the paired moves of size less
than two. If $l$ selected entries are among them, none of these $l$
entries meets the truncation threshold, and $\Delta_i=c_l+l\eta$ by
telescoping. For a fixed $0<l<d$ the corresponding old gaps are disjoint
intervals up to endpoints in $[p(u_{l+1}),p(u_l)]$, of total length at
most $t_l$. For $l=0,d$ the term $c_l$ vanishes. Using $\tilde g_i\le2g_i$
on the large gaps and $\sum g_i\le2n$, their total contribution is at most
\[
   8\left(\sum_{l=1}^{d-1} c_l t_l^3+d\eta(2n)^3\right)
   \le 8(405/\mathrm e^3+64),
\]
since $t^3e^{-t}\le27/\mathrm e^3$. This proves \eqref{eq:cubic}.

\paragraph{An estimate for maxima attained at different times.}
Maintain $H_0=0$ and $H_i$ equal to the maximum of $F_i$ over all
auxiliary lists seen so far, starting at zero. They also dominate the
current actual partial sums. On adjoining a new auxiliary list write
$H'_i=\max(H_i,F_i(\tilde z))$ and $b_i=H'_i-H_i$. Then
\begin{equation}\label{eq:contact}
  0\le b_i\le\Delta_i,\qquad
  b_i>0\ \Longrightarrow\ 2H'_i-H'_{i-1}-H'_{i+1}\le\tilde g_i.
\end{equation}
Indeed equality with the current partial sum holds at rank $i$ in the
second case and domination holds at the neighbors. The sequence
$\mu_i=H_i/i$ is nonincreasing, as the maximum of nonincreasing sequences.
We do not require the sequence $H_i$ to be concave.

For fixed $k$ put $r_i=H_i-H_{i-1}$ and
$V_k(H)=\frac12\sum_{i=1}^k(r_i-\mu_k)^2$. Bounding the increment of a
square by twice its final argument times the increment of its argument,
and using $\sum_{i\le k}(r'_i-\mu'_k)=0$, we get
\begin{align*}
 V_k(H')-V_k(H)
 &\le\sum_{i<k}(r'_i-r'_{i+1})b_i+(r'_k-\mu'_k)b_k\\
 &\le\sum_{i<k}\tilde g_i b_i .
\end{align*}
The last term of the first line is nonpositive by monotonicity of the
averages, and \eqref{eq:contact} bounds the other terms. Let $D$ denote
the final $H_1$. Sum over steps and apply H\"older's inequality with
weights $b_i$. At the end,
\begin{equation}\label{eq:variance}
 V_k\le (16^3 n)^{1/3}\left(\sum_{i<k}H_i\right)^{2/3}
       \le16 n^{1/3}(D k^2/2)^{2/3},
\end{equation}
using \eqref{eq:cubic}, $b_i\le\Delta_i$ and $H_i\le iD$.

For even $k$, the two halves of $r_1,\ldots,r_k$ have averages equidistant
from $\mu_k$. By the sum of squares bound in each half,
$V_k\ge k(\mu_{k/2}-\mu_k)^2/2$. Consequently
\[
   0\le\mu_{k/2}-\mu_k\le5 n^{1/6}D^{1/3}k^{1/6},\qquad
   \mu_k\le\sqrt{30n/k},
\]
the latter by Cauchy--Schwarz on each auxiliary list. Let $q$ be the
smallest positive integral power of two (including $1$) at least
$n^{1/3}/64$. Then $\mu_q\le44n^{1/3}$. If $q>1$, then $q<n^{1/3}/32$
and $\sum_{k=2,4,\ldots,q} k^{1/6}\le q^{1/6}/(1-2^{-1/6})<6n^{1/18}$.
Telescoping from $q$ down to one shows that $x_0=D/n^{1/3}$ satisfies
$x_0\le44+30x_0^{1/3}$, hence $x_0<256$. This gives
\eqref{eq:peakbound}. Finally, $3\log(n+2)\le9 n^{1/3}$ for $n\ge1$
and $\log(9/8)>1/9$ give \eqref{eq:params}.
\end{proof}

\section{Boolean comparisons by positive arithmetic}\label{sec:scalar}

For $R\ge1$ encode true by $R$ and false by $R^{-1}$. Negation is
reciprocation. Use the following arithmetic outputs for join and meet:
\begin{equation}\label{eq:scalar}
  O_R(X,Y)=\left(\frac1{X+Y}+\frac1{2R}\right)^{-1},\qquad
  I_R(X,Y)=\frac{XY}{X+Y}+\frac1{2R}.
\end{equation}
These are expressible using arithmetic means and reciprocals: take the
reciprocal of the mean of $2/(X+Y)$ and $1/R$, and use
$I_R(X,Y)=1/O_R(1/X,1/Y)$. In particular at $R=1$ every internal
quantity is one. The two outputs may share arithmetic subexpressions.

The choice of means matters. Using the ordinary arithmetic and harmonic
means directly as the two outputs would also fix one, but repeated
comparison of a true and a false wire initialized at $R,1/R$ would keep
the outputs reciprocal, with larger value $X'=(X+1/X)/2$. For $X\ge1$
this gives $X'-1\le(X-1)/2$. The resulting separation from one could
decay exponentially in the number of comparisons. In \eqref{eq:scalar}
the scale-dependent correction instead has a bounded additive cost in
the losses below.

\subsection{Separation of the two Boolean values}

Attach to a wire of numerical value $X$ a loss $x>0$ certifying
\begin{equation}\label{eq:scalar-cert}
       X\ge R/x\quad\text{if true},\qquad
       X\le x/R\quad\text{if false}.
\end{equation}
A source needs $x=1$, and negation preserves the loss. On two true
inputs of losses $x,y$, the join has loss at most $xy/(x+y)+1/2$ by
bounding $1/(X+Y)$ from above. The meet has loss at most $x+y$ since
its first summand is $1/(1/X+1/Y)$. By reciprocation the same two
bounds apply in the opposite order to two false inputs. On a true $X$
and a false $Y$,
\[
  O_R(X,Y)^{-1}\le X^{-1}+1/(2R),\qquad
  I_R(X,Y)\le Y+1/(2R).
\]
Thus the ideal update of the two slots is either
$(x+y,xy/(x+y))$ or $(x,y)$, up to order. Both preserve the product
and have maximum at most $x+y$. The corrections are at most $1/2$.
Taking $n=s$ in Lemma~\ref{lem:peaks} and $R=(9/8)^h$ therefore puts
every true wire above four and every false wire below $1/4$. The loss
analysis never asks the evaluator for a Boolean value in advance.

\subsection{A short-precision scalar evaluator}

We give a separate proof for scalars because it uses only logarithmically
many significant bits at the end of each stage. A more general matrix
method is developed later. We use elementary bit operations detailed in
Section~\ref{sec:uniformity}.

\begin{lemma}\label{lem:scalar-eval}
Consider a topologically ordered list of $m\ge1$ positive arithmetic
nodes consisting of sources $(9/8)^{\pm h}$, reciprocals and convex
combinations $pX+(1-p)Y$. The weights are fixed throughout evaluation,
possibly different at each node, and are dyadic with $O(\log D)$ bits,
where $D=8+m+h$ and $h\ge1$. Sharing arithmetic nodes is allowed. A
logspace-uniform bounded fan-in circuit of size $D^{O(1)}$ and depth
$h\log^{O(1)}D$ produces positive binary approximations whose logarithms
differ from the exact logarithms by less than $D^{-2}$ at every node.
\end{lemma}

\begin{proof}
Start with every value one. At scale $r=(9/8)^j$, let $y_v$ denote the
current approximation at node $v$. Set $B=40\lceil\log_2D\rceil$ and
$\tau=2^{-B}$. To pass from $r$ to $9r/8$, define rational functions
$\rho_v(w)$ of constant term one. Use $1+w,(1+w)^{-1}$ at the two
kinds of sources, and $1/\rho_a$ at a reciprocal of node $a$. At a convex
combination of nodes $a,b$ put
\begin{equation}\label{eq:weight}
  \theta=\frac{p y_a}{p y_a+(1-p)y_b},\quad
  q=\tau\lfloor\theta/\tau\rfloor,\quad
  \rho_v=q\rho_a+(1-q)\rho_b .
\end{equation}
The actual update multiplies $y_v$ by the degree-$B$ Taylor polynomial of
$\rho_v$ evaluated at $w=1/8$, then truncates the product to $B$ significant
binary digits, yielding $y'_v$. There is no rounding of series arithmetic.

\paragraph{Tail and local errors.}
For $|w|\le1/2$, the sources lie in
\[
       \{z:|z-1|\le |z+1|/3\}=\{z:|z-5/4|\le3/4\}.
\]
This disk is convex, avoids zero and is invariant under inversion. Thus
all the rational functions have no pole in the closed disk in $w$ and
have modulus at most two there. Averaging the expansion on $|w|=1/2$
against $e^{-ik\phi}$ gives $|[w^k]\rho_v|\le2^{k+1}$. This coefficient
argument needs only the geometric expansion of the linear factors of a
rational denominator whose zeros lie outside the circle. At $1/8$ the
discarded tail is at most $(2/3)4^{-B}$. The exact ratios there lie in
$[8/9,9/8]$ by induction. Since truncation to $B$ significant bits has
relative error at most $2\tau$, the actual multiplier
$t_v=y'_v/y_v$ differs from $\rho_v(1/8)$ by at most $4\tau$ and lies
in $[1/2,2]$. Exponents between $-h-2$ and $h+2$ suffice.

Define the local defect at a combination by
$e_v=\log y_v-\log(p y_a+(1-p)y_b)$. Its change in a stage is exactly
\[
        \log t_v-\log(\theta t_a+(1-\theta)t_b),
\]
with the \emph{unrounded} $\theta$ of \eqref{eq:weight}. The two
arguments of the logarithms differ by at most $9\tau$, by the multiplier
bounds and $|q-\theta|\le\tau$. They are at least $1/2$. At a reciprocal
the defect is $\log y_v+\log y_a$, and at a source it is the logarithmic
error relative to $r^{\pm1}$. In both cases the exact ratios satisfy the
required identity and the two logarithmic errors cost at most $16\tau$
in total. Hence every defect at the final stage has absolute value at
most $32h\tau$. If both inputs are within logarithmic error $u$, a
positive convex combination is within the same error, by bounding each
input between $e^{-u}$ and $e^u$ times its exact value. Reciprocation
also preserves this bound. A single induction along the list now gives
error at most $32mh\tau<D^{-2}$. Crucially, this last induction is not
applied afresh to the global errors at each scale.

\paragraph{Parallel series arithmetic.}
Write $c_{v,k}=[w^k]\rho_v$ and index the nodes from one. For $k\ge1$
the source coefficients are $[k=1]$ and $(-1)^k$. A combination uses its
rounded row from \eqref{eq:weight}. A reciprocal obeys
\begin{equation}\label{eq:scalar-series}
     c_{v,k}=-c_{a,k}-\sum_{i=1}^{k-1}c_{a,i}c_{v,k-i}.
\end{equation}
Thus $c_k=A c_k+u_k$, with $A$ strictly lower triangular, the same at
every order, and $u_k$ known from lower orders. Repeated parent indices
are combined by addition. If $t$ is the least power of two at least $m$,
then $c_k=S_t u_k$, where
\begin{equation}\label{eq:doubling}
     S_j=\sum_{i=0}^{j-1}A^i,\qquad
     S_{2j}=S_j+A^jS_j,\qquad A^{2j}=(A^j)^2 .
\end{equation}
Only $B$ orders are processed in sequence, each by parallel arithmetic.

For completeness, the denominator of $c_{v,k}$ divides $2^{kBv}$.
Induct on order, and then on node index. A combination adds at most $B$
fractional bits to earlier entries. In \eqref{eq:scalar-series} the two
indices in a product give $ia+(k-i)v\le kv$. Therefore inputs to order
$k$ can use $kBm$ fractional bits in total per product. The geometric
sum adds at most $tB$ such bits. Using $(k+3)Bm$ temporary fractional bits
and returning \emph{exactly} to $kBm$ after the multiplication suffices.
The absolute row sums of $A$ are at most one, those of $S_t$ at most $t$,
and the convolutions have absolute sums at most $k2^{k+2}$ by the
coefficient bound. This bounds intermediate integer parts as well.
Exponent alignment in \eqref{eq:weight} uses $O(h+B+\log D)$ bits;
the rounded quotient can even be found by comparing all $2^B+1$
candidates in parallel. Substitution at $1/8$ uses binary shifts, and
selection of the leading significant digits uses comparisons. All
temporary words thus have polynomial length and each stage has
polylogarithmic bit depth.
\end{proof}

Applying the lemma to \eqref{eq:scalar} with $p=1/2$ and testing against
one recovers all bits. The arithmetic list uses a constant number of nodes
per record. Together with the uniformity and space argument in
Section~\ref{sec:uniformity} this proves Theorem~\ref{th:boolean}.

\section{Positive arithmetic for the lattice of height two}\label{sec:planes}

The extension requires a representation in which distinct atoms are
complementary but need not be orthogonal. Throughout, $A\preceq B$ means
that $B-A$ is positive semidefinite, and $\norm{\cdot}$ denotes the
operator norm. We identify a subspace with its orthogonal projection when
the meaning is clear.

\subsection{A matrix model with rational coordinates}

Let $Z=\diag(1,-1)$ and let $X$ exchange the two standard basis vectors.
For $1\le j\le N$ put
\[
  \Gamma_j=Z^{\otimes(j-1)}\otimes X\otimes I_2^{\otimes(N-j)},
  \qquad \gamma(v)=\sum_j v_j\Gamma_j .
\]
These real symmetric matrices $\Gamma_j$ square to the identity, have
trace zero and anticommute in distinct positions: just one tensor factor
contributes the sign from $XZ=-ZX$. Consequently
\begin{equation}\label{eq:cliff}
     \gamma(u)\gamma(v)+\gamma(v)\gamma(u)=2(u\cdot v)I .
\end{equation}
Take the unit vectors $n_i=(e_i-\mathbf 1/N)/\sqrt{1-1/N}$ and set
\[
 G_i=\gamma(n_i),\qquad P_i=(I+G_i)/2,\qquad Q_i=I-P_i,
 \qquad \sigma=\frac{N}{2(N-1)}.
\]
Since $G_i^2=I$ and $\tr G_i=0$, the projections $P_i,Q_i$ have half
rank. Compressing \eqref{eq:cliff} to the two eigenspaces gives
$P_i\gamma(v)P_i=(n_i\cdot v)P_i$ and
$Q_i\gamma(v)Q_i=-(n_i\cdot v)Q_i$. For $i\ne j$ this implies
\begin{equation}\label{eq:angle}
                 P_iQ_jP_i=\sigma P_i,\qquad Q_iP_jQ_i=\sigma Q_i.
\end{equation}
The images of two distinct $P_i$ have zero intersection and therefore
span the whole space; the same holds for the $Q_i$. Thus $0,P_i,I$
realize $\bot,i,\top$, with intersection and span as meet and join.

Only the following coordinate space and its complexification are needed:
\begin{equation}\label{eq:coord}
    A=(a,z)=aI+\sum_i z_iG_i,\qquad \sum_i z_i=0,
    \qquad \ip{z}{y}=\frac{N}{N-1}\sum_i z_i y_i .
\end{equation}
Here the form is bilinear, also after complexification. As $\sum_iG_i=0$,
the vector coordinate of $P_i$ is $(e_i-\mathbf1/N)/2$ and its scalar
coordinate is $1/2$. On zero-sum vectors the square of the vector part
is $\ip{z}{z}I$ by \eqref{eq:cliff}; trace and this identity give uniqueness
of the real coordinates, hence also of their complex extension. Define
$\widehat A=(a,-z)$ and $d_A=a^2-\ip{z}{z}$. For $B=(b,y)$ we have
\begin{align}
 A^{-1}&=\widehat A/d_A, &
 A\circ B&:=\tfrac12(AB+BA)
           =(ab+\ip{z}{y},ay+bz),\label{eq:jordan}\\
 \ell_{P_i}(A)&=a+\tfrac{N}{N-1}z_i, &
 \ell_{Q_i}(A)&=a-\tfrac{N}{N-1}z_i.\label{eq:ell}
\end{align}
The inverse formula follows from $A\widehat A=d_AI$. If $d_A=0$ and $A$
were invertible then $\widehat A=0$, a contradiction.
In \eqref{eq:ell}, $EAE=\ell_E(A)E$. For a real unit vector $u$,
conjugation by the orthogonal matrix $\gamma(u)$ acts on $\gamma(v)$ by
$v\mapsto2(u\cdot v)u-v$. Taking $u=\mathbf1/\sqrt N$ implements the hat
on this space. Composing it with the conjugation for
$u=(e_i-e_j)/\sqrt2$ exchanges coordinates $i,j$. Thus the hat and all
atom permutations are orthogonal conjugations. None of these large
matrices need be constructed: the coordinates $a,z_1,\ldots,z_{N-1}$
suffice and all the displayed coordinate operations are rational.

\subsection{The arithmetic operations and their normalization}

For a Boolean wire use dimension one, $\sigma=1$, the identity hat, and
the projections $0,1$. For either type, initialize a value with projection
$S$ at
\[
                         RS+R^{-1}(I-S).
\]
For this mixed construction use the following \emph{raw} outputs $H$;
the Boolean comparator in this table replaces \eqref{eq:scalar} when
working in a mixed network.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Operation & Raw numerical output or outputs \\
\midrule
Meet, join of the same type & $(A^{-1}+B^{-1})^{-1},\quad A+B$ \\
Duality & $\sigma\widehat{A^{-1}}$ \\
Pack along $(i,j)$ & $X P_i+Y P_j$ \\
Split along $i$ & $1/\ell_{P_i}(A^{-1}),\quad \ell_{Q_i}(A)/\sigma$ \\
\bottomrule
\end{tabular}
\end{center}
Apply the following correction independently to every output in the
table. Let $B_0$ be the raw value of \emph{that output} with its local
inputs set to identity matrices of their respective types. Put
\begin{equation}\label{eq:correct}
      L_{\rm c}=I-(B_0+I)^{-1},\qquad
      Y=\big((H+I/R)^{-1}+L_{\rm c}/R\big)^{-1} .
\end{equation}
Rewiring and permutations of atoms act directly, without correction.
At $R=1$ all external ports equal their identities, because
$(B_0+I)^{-1}+L_{\rm c}=I$. Hence all internal nodes at this starting scale
can be computed from local data in parallel.

\begin{lemma}\label{lem:realbounds}
For all $R\ge1$ the arithmetic construction consists of sources $R,R^{-1}$,
linear rows and inverse rows. Every real node value is positive definite
with spectrum in $[(cR)^{-1},cR]$ for an absolute constant $c$ independent
of $P,N$. Each linear row admits an extension to complex matrices of the
form
\begin{equation}\label{eq:kraus}
                    F(A)=\sum_l V_l^* A_{p_l} V_l,
\end{equation}
where $p_l$ are parent indices, possibly repeated. Its norm for the
maximum of the input operator norms is bounded by an absolute constant.
\end{lemma}

\begin{proof}
The spectrum of $P_i+P_j$ is contained in
$[1-\sqrt{1-\sigma},1+\sqrt{1-\sigma}]$, since
$(G_i+G_j)^2/4=(1-\sigma)I$ for $i\ne j$. In particular every $B_0$ in
the table has spectrum in $[1/4,2]$, using $1/2<\sigma\le3/4$ for plane
wires. Hence $I/5\preceq L_{\rm c}\preceq I$. Order reversal by inversion
(obtained by conjugating a positive inequality to one against $I$)
gives
\begin{equation}\label{eq:boundedoutput}
         I/(2R)\preceq Y\preceq 5RI,\qquad
         Y\preceq H+I/R,\qquad Y^{-1}\preceq H^{-1}+I/R .
\end{equation}
These bounds restart at each external port, so constants need not be
multiplied along the network.

For \eqref{eq:kraus}, addition, positive scaling and orthogonal
conjugation have the indicated form. A compression functional is obtained
by taking any unit vector in the image of its projection. The map
$x\mapsto xB$ for scalar $x$ and fixed $B\succeq0$ has the required form
by decomposing $B$ as a sum of outer products. An initialization or a pack
is \emph{one} linear row, not two intermediate singular nodes. The
correction uses rows adding a scalar times $I$ or $L_{\rm c}$, separated by
inversions. The fixed matrix $L_{\rm c}$ is a rational row parameter computed
by \eqref{eq:jordan}, not an extra varying node. Every linear row sends
the all-identity tuple to a matrix bounded above and below by positive
absolute multiples of $I$. This proves the internal spectral bounds by
order comparison through the bounded number of rows in a single
operation. For the norm assertion, stack the $V_l$ vertically into $V$;
then $F(A)=V^*\diag(A_{p_l})V$ and $\norm V^2=\norm{F(I,\ldots,I)}$.
\end{proof}

\subsection{Two directional certificates}

For a wire of semantic projection $S$ and numerical value $A$, take
positive semidefinite $C,D$ supported \emph{exactly} on $S$ and $I-S$,
respectively, with zero matrix on empty support. Require
\begin{equation}\label{eq:cert}
  SA^{-1}S\preceq C/R,\qquad (I-S)A(I-S)\preceq\sigma D/R .
\end{equation}
Writing $C^+$ for the inverse on its support extended by zero, these
conditions are equivalent to
\begin{equation}\label{eq:cert2}
                A\succeq RC^+,\qquad A^{-1}\succeq (R/\sigma)D^+ .
\end{equation}
For the first equivalence put $U=\sqrt R A^{-1/2}(C^+)^{1/2}$.
The compressed inequality is equivalent to $U^*U\preceq I$ and the
uncompressed one to $UU^*\preceq I$; both say $\norm U\le1$. The second
equivalence follows with $A$ replaced by $A^{-1}$. In general one cannot
invert a compressed matrix in place of compressing its inverse.

Initialize with $(C,D)=(S,(I-S)/\sigma)$. If $(C,D),(E,F)$ certify
inputs of projections $S,T$, let $W,V$ project onto their intersection
and span. For the raw meet and join, respectively, use
\begin{align}
  C_{\wedge}&=W(C+E)W, & C_{\vee}&=(C^++E^+)^+,\label{eq:plus}\\
  D_{\wedge}&=(D^++F^+)^+, & D_{\vee}&=(I-V)(D+F)(I-V).
  \label{eq:minus}
\end{align}
The compressed sums follow by \eqref{eq:cert}. For the other two, add
the bounds in \eqref{eq:cert2}; the kernel of a sum of positive
semidefinite matrices is the intersection of their kernels. Duality
changes $S$ to $\widehat{I-S}$ and $(C,D)$ to $(\widehat D,\widehat C)$,
as is seen using $H^{-1}=\widehat A/\sigma$. The factor $\sigma$ in
duality is important for this exact exchange. Atom permutations act on
all three matrices by the same conjugation. By \eqref{eq:boundedoutput},
the correction on a raw output of projection $S$ needs only
\begin{equation}\label{eq:charge}
                C\longmapsto C+S,\qquad D\longmapsto D+(I-S)/\sigma .
\end{equation}
The remaining raw operations and the size of all these certificates are
treated next.

\section{Conservation and leading products of four slots}\label{sec:slots}

We encode the size of each certificate by at most two slots. An empty
support has no slots. A nonempty Boolean direction has one slot, the
number in \eqref{eq:scalar-cert}. For a positive plane direction, an atom
has certificate $xP_i$ and one slot $x$. In the negative direction exchange
$P_i$ and $Q_i$ throughout, including in the full-support formula below.
Consequently a plane wire always carries a total of two slots: the split
between the two directions is $0+2$, $1+1$ or $2+0$.

\subsection{The cone for full support}

In the positive direction take
\begin{equation}\label{eq:cone}
 C=C(w)=\sigma^{-1}\sum_i w_iQ_i,\qquad w_i\ge0,\quad
 W_0=\sum_i w_i,\quad r_i=\ell_{P_i}(C)=W_0-w_i,
\end{equation}
with at least two positive weights, so that $C$ is positive definite.
The compression formula follows from \eqref{eq:angle}. Define
\begin{equation}\label{eq:delta}
   \delta=\delta(C)=\sigma d_C=\sum_{i<j}w_iw_j,\qquad
   C^{-1}=\frac{\sum_i w_i P_i}{\delta},\qquad
   \ell_{Q_i}(C^{-1})=\frac{\sigma r_i}{\delta} .
\end{equation}
Indeed, $4\sigma^2 d_C=W_0^2-\norm{\sum_i w_i n_i}^2$
by \eqref{eq:coord}, and $n_i\cdot n_j=-1/(N-1)$ for $i\ne j$.
The last two identities now follow from inversion and compression.
Use the slots
\begin{equation}\label{eq:ab}
          a=\max_i r_i,\qquad b=\delta/a
                =\min_i\frac{\sigma}{\ell_{Q_i}(C^{-1})} .
\end{equation}
In particular both slots are nondecreasing in the matrix order on this
cone. For $i\ne j$ and $s_0=\sum_{l\notin\{i,j\}}w_l$,
\[
       r_i r_j-\delta=\tfrac12\Big(s_0^2+
                              \sum_{l\notin\{i,j\}}w_l^2\Big)\ge0.
\]
Hence $\delta/r_i\le a$ for each $i$ and $b\le a$. Also
$\delta\ge a\min_i w_i$, so $W_0\le a+b$ and $\norm C\le4a$.

Adding $tI$, $t\ge0$, adds $t/(N-1)$ to each weight since
$\sum Q_i=NI/2$. It replaces $a$ by $a+t$ and $\delta$ by
\[
       \delta+tW_0+\sigma t^2\le (a+t)(b+t).
\]
Thus $b$ increases by at most $t$. This also describes $tI$ by uniform
weights when starting from zero. It follows that initial slots are at
most two and \eqref{eq:charge} increases each paired slot by at most two.
All statements are identical for the negative cone with the projections
exchanged.

\subsection{Packing and splitting}

Take Boolean losses $x,y$ for numerical inputs $X,Y$. If both bits are
true, packing along $(i,j)$ gives
\[
  H\succeq R(P_i/x+P_j/y),\qquad
  C=(P_i/x+P_j/y)^{-1}=(yQ_i+xQ_j)/\sigma .
\]
For the last equality use $d_{P_i/x+P_j/y}=\sigma/(xy)$.
If both bits are false, $H\preceq(xP_i+yP_j)/R$, so use
$D=(xP_i+yP_j)/\sigma$ in the negative cone. In either case the two
slots are $x+y,xy/(x+y)$: at least one weight is zero because $N\ge3$.
When just the first bit is true, $H\succeq RP_i/x$ and
$Q_i H Q_i=\sigma Y Q_i$. Thus $(xP_i,yQ_i)$ works; interchange the
labels and losses for the other mixed case. These updates satisfy
\eqref{eq:prod}.

For a split along $i$, write $H_1=1/\ell_{P_i}(A^{-1})$ and
$H_2=\ell_{Q_i}(A)/\sigma$. The table gives valid losses in output order.
Here $r_i,\delta$ belong to the indicated full certificate in its own
direction.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Input and certificates & Bits & Losses \\
\midrule
$\top$, full $C$ & $11$ & $r_i,\delta/r_i$ \\
$\bot$, full $D$ & $00$ & $\delta/r_i,r_i$ \\
$i$, $(xP_i,yQ_i)$ & $10$ & $x,y$ \\
$j\ne i$, $(xP_j,yQ_j)$ & $01$ & $y,x$ \\
\bottomrule
\end{tabular}
\end{center}
At the top, \eqref{eq:cert} bounds $H_1^{-1}$ by $r_i/R$, and
\eqref{eq:cert2} gives $H_2\ge R\ell_{Q_i}(C^{-1})/\sigma=Rr_i/\delta$.
At the bottom, $H_2\le r_i/R$ and
$H_1^{-1}\ge R\ell_{P_i}(D^{-1})/\sigma=Rr_i/\delta$. The matching atom
case is \eqref{eq:cert}. For a different atom, \eqref{eq:angle} and
\eqref{eq:cert2} give
\[
 H_1^{-1}\ge R\ell_{P_i}(Q_j)/(\sigma y)=R/y,\qquad
 H_2\ge R\ell_{Q_i}(P_j)/(\sigma x)=R/x .
\]
In the full cases the output product is $ab$ and both losses are at most
$a$. In the atom cases the pair is merely permuted. This proves
\eqref{eq:prod} for every split, regardless of earlier choices of atoms.

\subsection{Comparisons}

\begin{lemma}\label{lem:four}
The raw comparison rules \eqref{eq:plus}--\eqref{eq:minus} preserve the
certificate forms above and satisfy \eqref{eq:prod} on the combined list
of at most four slots.
\end{lemma}

\begin{proof}
It suffices to work in the positive direction: the negative direction
uses the same rules with the roles of the outputs reversed. If a largest
$j$-fold product takes $l$ slots from one direction and $j-l$ from the
other, its bound is $e_l(x^+)e_{j-l}(x^-)$, one summand of
$e_j(x^+\sqcup x^-)$. Slot counts add across the two directions, and
total products multiply.

An empty support leaves the other certificate unchanged. Two nonempty
Boolean supports, or two equal atoms, give $x+y,xy/(x+y)$.
Distinct atoms give an empty intersection and a full span, with these
same two slots by the two-true packing calculation. It remains to handle
one or two full certificates.

\paragraph{Full support and one atom.}
For $C=C(w)$ with slots $a,b$ and the atom $xP_i$, the intersection has
slot $m=x+r_i$. The span has certificate
\begin{equation}\label{eq:oneatom}
 K=(C^{-1}+P_i/x)^{-1}=\frac{xC+\delta Q_i/\sigma}{m},\quad
 w'_j=\frac{x w_j+\delta[j=i]}{m},\quad \delta(K)=x\delta/m .
\end{equation}
Indeed, expansion of $d$ gives $d_{B+tP_i}=d_B+t\ell_{Q_i}(B)$.
Apply this to $B=C^{-1}$ and use \eqref{eq:delta}. Let $a',b'$ be
the slots of $K$. We have $m\le x+a$ and $a'\le a$ because $K\preceq C$.
Moreover
\[
  ma'=\max_j\{x r_j+\delta[j\ne i]\}\le xa+ab,
  \qquad a'b'=xab/m\le ab.
\]
These bound every possible largest pair by $e_2(a,b,x)$, and the product
of all three is $xab$.

\paragraph{Two full supports.}
Let $C,E$ have slots $(a,b),(c,e)$ respectively. Write
$\delta=ab$, $\epsilon=ce$, $J=C+E$, $\Delta=\delta(J)$, and
$K=(C^{-1}+E^{-1})^{-1}$. Directly,
\begin{equation}\label{eq:twofull}
       K=\frac{\epsilon C+\delta E}{\Delta},\qquad
       \delta(K)=\frac{\delta\epsilon}{\Delta}.
\end{equation}
To see this, use $C^{-1}=\sigma\widehat C/\delta$ and its analogue for
$E$. Expanding the quadratic form $d$ gives
$d_{\epsilon C+\delta E}=\delta\epsilon d_{C+E}$, which proves both
identities. Thus both outputs stay in the cone. Write their slots as
$(A,B)$ for $J$ and $(F,G)$ for $K$, larger slot first. Then
\begin{equation}\label{eq:two-sums}
     A\le a+c,\quad A\ge F,\qquad
     AB=\Delta\le ab+ce+(a+b)(c+e).
\end{equation}
The first two bounds use linearity of compression and $J\succeq K$.
The cross terms in $\delta(J)$ are at most the product of the two weight
sums, proving the third.

For fixed $i$ the function
\[
    \frac{\delta(C)}{r_i(C)}=w_i+\frac12\left(r_i(C)-
                 \frac{\sum_{j\ne i}w_j^2}{r_i(C)}\right)
\]
is superadditive in the weights, by
$(u+v)^2/(s+t)\le u^2/s+v^2/t$ for $s,t>0$. Choose $i$ with
$r_i(J)=A$. It follows that $B\ge b+e$. From \eqref{eq:twofull},
\[
     ABF\le ace+abc=ac(b+e),\qquad AF\le ac.
\]
The largest slot is $A$. The largest pair is $AB$ or $AF$, each at most
$e_2(a,b,c,e)$ by these bounds. The largest triple is $ABF$ or $AFG$;
the former is bounded above by $ace+abc$ and the latter by
$abce/B\le ace$. Both bounds are at most $e_3(a,b,c,e)$. Finally
$ABFG=abce$, as required.
\end{proof}

\subsection{Recovering the exact port values}\label{sec:decode}

Duality and permutation of atoms merely exchange or relabel the slots
before correction. Combining Lemma~\ref{lem:four}, the packing and
splitting calculations, and the charge \eqref{eq:charge}, we can apply
Lemma~\ref{lem:peaks} with $n=P$. Put $R_*=(9/8)^h$ with this choice
of $h$. Since each certificate has norm at most four times its largest
slot, at $R_*$ both right sides of \eqref{eq:cert} have norm at most
$\varepsilon=2^{-16}$.

Use the bounded readout
\begin{equation}\label{eq:decode}
      M(A)=(I+A^{-1})^{-1}=I-(I+A)^{-1}.
\end{equation}
It lies between $0$ and $I$, with $M(A)\preceq A$ and
$I-M(A)\preceq A^{-1}$. Relative to $S$ and $I-S$, the two diagonal
blocks of $M(A)-S$ therefore have norm at most $\varepsilon$. For unit
vectors $u,v$ in the respective subspaces,
$|u^*M(A)v|^2\le(u^*M(A)u)(v^*M(A)v)\le\varepsilon$ by positivity.
The self-adjoint matrix of the off-diagonal blocks has the norm of one
such block, as is seen by squaring. Thus
$\norm{M(A)-S}\le\varepsilon+\sqrt\varepsilon$. For a positive
definite approximation $y$ with $\norm{y-A}\le1/32$,
\[
 \norm{M(y)-M(A)}
 =\norm{(I+y)^{-1}(y-A)(I+A)^{-1}}\le1/32.
\]
Compute the signature consisting of $\ell_{P_i},\ell_{Q_i}$ for all $i$,
or simply the scalar on a Boolean wire. Two distinct candidates among
$0,I,P_1,\ldots,P_N$ differ in some signature coordinate by at least
$1/2$: for two atoms take $\ell_{P_i}(P_i-P_j)=\sigma$, and the extreme
elements are distinguished by a matching compression. Each functional has
norm one. The unique signature within $1/8$ in maximum norm of that of
$M(y)$ is therefore the exact answer. This test uses only rational
coordinates and comparisons.

\section{Changing the matrix scale with local residuals}\label{sec:continuation}

We now approximate the arithmetic rows of Section~\ref{sec:planes} at
$R_*=(9/8)^h$. A direct propagation of absolute errors through inverse
rows would give a factor depending on $R_*$ for each such row. Instead,
we hold the additive error of each equation fixed during a short change
of scale. This allows an estimate on a common complex disk and charges
only the \emph{new} errors caused by truncation and rounding.

Let $m\ge1$ be an upper bound on the total number of independent scalar
coordinates of all arithmetic nodes, so $m=O((P+1)N)$ suffices with
padding. Write $X_v(r)$ for the exact solution at scale $r$ and
$F_v(\cdot\,;r)$ for the local operation. Only the sources depend
explicitly on $r$. We will use
\begin{equation}\label{eq:precision}
 \begin{gathered}
    \ell=\lceil\log_2(m+N+h+8)\rceil,\qquad D=2^{h+2},\\
    B=8(h+\ell+4),\qquad \tau=2^{-B},\qquad
    M=2^{\lceil\log_2 B\rceil}.
 \end{gathered}
\end{equation}
For these explicit constants note that at $r=1$ all node spectra lie in
$[1/4,3]$. For raw outputs this follows from the bounds on $B_0$ in
Lemma~\ref{lem:realbounds}; before correction the only other operations
are inversion of identities, sums of two such inverses, compression of an
identity and conjugation. In the correction the spectra of $B_0+I$ lie
in $[5/4,3]$, its inverse lies between $I/3$ and $I$, and the final two
values are identities. The linear rows can all be taken of norm at most
two by inspecting their all-identity inputs in \eqref{eq:kraus}.
Order preservation by the linear rows and order reversal by inversion
give, by induction,
\begin{equation}\label{eq:relative}
        X_v(1)/r\preceq X_v(r)\preceq r X_v(1)\qquad(1\le r\le R_*).
\end{equation}
In particular $\norm{X_v(r)},\norm{X_v(r)^{-1}}\le D$.

\subsection{A common disk for one stage}

At $r=(9/8)^j$, let $y_v$ be the current positive definite approximations.
Write $y_{\pa(v)}$ for the tuple of parents. Define, including at sources,
\begin{align}
 E_v&=y_v-F_v(y_{\pa(v)};r),\label{eq:localerr}\\
 Y_v(w)&=F_v(Y_{\pa(v)}(w);r(1+w))+E_v .\label{eq:frozen}
\end{align}
The residual $E_v$ does not change with $w$. Thus $Y_v(0)=y_v$ at every
node, with no requirement that $y_v$ solve the unperturbed equations.

\begin{lemma}\label{lem:disk}
Set $e=\max_v\norm{E_v}$. If $2mDe\le1/6$, all the rational matrix
functions $Y_v$ are pole-free on $|w|\le1/2$ and satisfy
$\norm{Y_v},\norm{Y_v^{-1}}\le3D$ there. They are positive definite on
the real segment. At the center,
\begin{equation}\label{eq:residual-bound}
                  \max_v\norm{y_v-X_v(r)}\le8mD^2 e .
\end{equation}
\end{lemma}

\begin{proof}
Use the exact old solution $X_v=X_v(r)$ only for the analysis. Normalize
by the two-sided congruence $Z_v=X_v^{-1/2}Y_v X_v^{-1/2}$. For
$0\le q<1$ consider the set $\mathcal D_q$ of complex matrices given by
either of the equivalent inequalities
\begin{equation}\label{eq:ball}
 \norm{(Z-I)(Z+I)^{-1}}\le q
 \quad\Longleftrightarrow\quad
 \norm{Z-a_q I}\le b_q,\qquad
 a_q=\frac{1+q^2}{1-q^2},\quad b_q=\frac{2q}{1-q^2}.
\end{equation}
Indeed square $\norm{(Z-I)u}\le q\norm{(Z+I)u}$ for all vectors $u$ and
complete the square. Conversely the ball on the right forces the
Hermitian part of $Z$ to be at least $(a_q-b_q)I=(1-q)I/(1+q)$, so
$Z$ and $Z+I$ are invertible. No normality assumption is involved.
Inverting $Z$ negates the transform on the left, hence preserves the
ball. Both $Z$ and its inverse have norm at most $(1+q)/(1-q)$.

Before the addition of $E_v$, an inverse row normalizes to $Z_p^{-1}$
because $X_v=X_p^{-1}$. For a linear row \eqref{eq:kraus} the normalized
map is
\[
        (Z_p)_p\longmapsto \sum_l W_l^*Z_{p_l}W_l,
   \qquad W_l=X_{p_l}^{1/2}V_l X_v^{-1/2},\qquad \sum_l W_l^*W_l=I.
\]
This is an isometric compression of a block diagonal matrix, so it
preserves the ball about $a_q I$ for the maximum of the input norms.
The use of $X$ rather than $y$ is what makes the normalized map unital.
The normalized residual has norm at most $De$. Since $a_q$ increases and
$(b_q-a_q)'=2/(1+q)^2\ge1/2$, enlarging the parameter from $q$ to
$q+2De$ absorbs that perturbation whenever the latter parameter is at
most $1/2$.

For $|w|\le1/2$ the two unperturbed normalized sources are $1+w$ and
its reciprocal, with parameter $|w|/|2+w|\le1/3$. By induction the
parameter at any node is at most $1/3+2mDe\le1/2$. The required inverses
exist throughout the disk, and the rational functions have no poles
there. Undoing the congruence gives the stated norm bounds. On the real
segment the matrices are real symmetric with positive definite normalized
values, hence positive definite. At $w=0$ the starting parameter is zero,
so $q\le2mDe$ and $\norm{Z-I}\le2q/(1-q)\le4q$.
Undoing the congruence proves \eqref{eq:residual-bound}.
\end{proof}

\subsection{The rounding schedule}

Compute the local rational starting values $X_v(1)$ and round each
independent coordinate to the nearest multiple of $\tau$, breaking ties
away from zero. After that, in each of $h$ stages compute $Y_v$ modulo
$w^M$ exactly, evaluate this polynomial at $w=1/8$, and round once in
the same way. The dependent last vector coordinate is always minus the
sum of the others. The next section implements this instruction in
polylogarithmic bit depth per stage.

\begin{lemma}\label{lem:round}
The approximations stay positive definite. At the final scale they satisfy
$\norm{y_v-X_v(R_*)}\le1/32$ simultaneously for all $v$.
\end{lemma}

\begin{proof}
Suppose the residuals allow Lemma~\ref{lem:disk}. The same circular
average as in Lemma~\ref{lem:scalar-eval}, taking the matrix norm after
integration, gives $\norm{[w^k]Y_v}\le3D\,2^k$. There is no matrix
dimension factor. Substitution at $1/8$ after truncation has tail norm
at most $4D\,4^{-M}\le\tau$. Each $G_i$ has norm one, so rounding the
$N$ independent coordinates, including the implied change of the last
component, costs at most $(N-1/2)\tau$ in norm. Put $T_v=Y_v(1/8)$
and $\Delta_v=y'_v-T_v$ for the updated approximations. Then
\[
           \norm{\Delta_v}\le2N\tau\le1/(12D),\qquad
           y'_v\succeq I/(4D),
\]
since $T_v\succeq I/(3D)$. At the new scale $r'=9r/8$ the exact identity
\begin{equation}\label{eq:new-error}
 E'_v-E_v=\Delta_v+F_v(T_{\pa(v)};r')-F_v(y'_{\pa(v)};r')
\end{equation}
holds by \eqref{eq:frozen}. The last difference vanishes at a source.
Its Lipschitz factor on this pair of arguments is at most two at a linear
row and at most $12D^2$ at an inverse row, by
$A^{-1}-B^{-1}=A^{-1}(B-A)B^{-1}$. Each stage thus adds at most
$32ND^2\tau$ to the residual bound, with \emph{no} factor multiplying the
old residual. Initial rounding incurs at most the same cost, by the same
calculation with exact starting data and no Taylor tail.

For $e_* =32(h+1)ND^2\tau$, \eqref{eq:precision} gives
\[
          8mD^2 e_*\le 2^{16+4h+3\ell-B}<1/32,
          \qquad 2mDe_*<1/6.
\]
This closes the induction from initialization through all $h$ stages.
Apply \eqref{eq:residual-bound} at the final scale to conclude.
\end{proof}

\section{Parallel computation of the truncated series}\label{sec:series}

Processing $M$ coefficients in sequence at every stage could lose another
factor of order $h$. We instead double the number of correct coefficients.
For background on series Newton iteration for scalar algebraic functions
see Kung and Traub \cite[Section 5, pp.~250--251]{KT}. The reduction to a
system with zero constant Jacobian, its arithmetic depth and its integer
widths are proved here.

\subsection{An increment system of degree two}

Work over the rational coordinates \eqref{eq:coord} modulo $w^M$. Write
$U=Y-y$ so that $U(0)=0$. From \eqref{eq:frozen} the two source
increments are $rw$ and $r^{-1}\sum_{k=1}^{M-1}(-w)^k$, using
$r=9^j/8^j$ exactly. At linear rows the same linear map acts on
increments. At an inverse row with old parent $p$, parent increment $H$
and output increment $V$, we must have
\begin{equation}\label{eq:vinv}
                  V=(p+H)^{-1}-p^{-1} .
\end{equation}
The last term is the exact inverse of the old parent, not the old
approximation at the output. This distinction implements the frozen
additive residual before any denominators are cleared.

Let $L_p X=p\circ X$ for the symmetric product of \eqref{eq:jordan}.
Since $(p+H)\circ(p^{-1}+V)=I$, the equation is
\begin{equation}\label{eq:quadraticinverse}
          V=-L_p^{-1}\big(H\circ p^{-1}+H\circ V\big).
\end{equation}
For $p=(a,z)$ positive definite, $a>0$ and $d_p>0$ since its eigenvalues
are $a\pm\sqrt{\ip{z}{z}}$. The inverse of $L_p$ on this space is explicit:
\begin{equation}\label{eq:Linv}
    L_p^{-1}(s,u)=(c,v),\qquad
    c=\frac{as-\ip{z}{u}}{d_p},\qquad v=\frac{u-cz}{a}.
\end{equation}
Indeed these solve $ac+\ip{z}{v}=s$, $av+cz=u$ and respect the zero-sum
constraint. On scalars $L_p^{-1}$ is division by $p$. For given $H$ with
zero constant term, \eqref{eq:quadraticinverse} determines $V$ uniquely
order by order. Since the ordinary matrix inverse in \eqref{eq:vinv} is
a solution, this derivation requires no commutation of $p$ with $H$.

List the coordinates in topological order and pad with unused coordinates
as needed. Equations \eqref{eq:quadraticinverse} and the other rows have
the form
\begin{equation}\label{eq:rawsystem}
                U=u(w)+AU+Q_0(U,U).
\end{equation}
Here $A$ is an $m\times m$ strictly lower block triangular matrix: a
linear term uses only parents, even though a quadratic term may use the
increment at its own row. The map $Q_0$ is bilinear and need not be
symmetric. Coefficients can be generated on the coordinate basis, using
$e_i-e_N$ for the vector part and the scalar unit for the other direction.
Repeated indices contribute by addition.

\subsection{Eliminating the linear part over integers}

The entries of $A,Q_0,u$ have rational representations of polynomial bit
length in $m+N+h+2$. To see this, the old coordinates are dyadics with
$B$ fractional bits and $O(h+\log(N+2))$ integer bits. Indeed the norm of
each rounded matrix is at most $4D$ by the disk and rounding estimates,
and its real coordinates are bounded by its norm by the eigenvalue
formula. The dependent coordinate can be formed by summation. The
products, inversions and dot products in
\eqref{eq:jordan}, \eqref{eq:ell}, \eqref{eq:correct} and \eqref{eq:Linv}
use a bounded number of layers of rational operations and sums of
polynomially many terms. For each such sum use the product of its
denominators once, multiplying each numerator by the complementary
product. At each of this bounded number of layers the word length thus
grows by at most a polynomial factor. This argument also covers the
starting tables at $r=1$; the exact scale powers have $O(h+1)$ bits.
No determinant of dimension depending on $N$ is expanded.

Take $d$ to be the product of the positive denominators of all entries
of $A,Q_0,u$, using $0/1$ for unused entries. There are at most
$m^2+m^3+mM$ of them. Put bars over arrays to denote multiplication by
$d$. These arrays are integral, formed by complementary products as above.
For $t$ the least power of two at least $m$, compute
\begin{equation}\label{eq:intgeom}
    G_i=\sum_{l=0}^{i-1}d^{i-1-l}\bar A^l,\qquad G_1=I,\qquad
    G_{2i}=(d^i I+\bar A^i)G_i
\end{equation}
by doubling up to $t$, squaring $d^i,\bar A^i$ at the same time. Since
$A^t=0$, we have $G_t(dI-\bar A)=d^t I$. Put
\[
    \Lambda=d^t,\qquad g=G_t\bar u,\qquad J=G_t\bar Q_0,
\]
where the last product acts on the output index. Thus
$\Lambda U=g+J(U,U)$. Formally rescale the series by
\begin{equation}\label{eq:integer}
  X(w)=\Lambda^{-1}U(\Lambda^2w),\qquad
  X=f+J(X,X),\qquad f_0=0,\quad f_k=\Lambda^{2k-2}g_k\ (k\ge1).
\end{equation}
All coefficients in the equation are integers. This is a change of
formal variable only, not evaluation of a rational function outside its
disk of convergence. Each positive degree of $X$ is uniquely determined
over the integers by smaller degrees and $f$.

\subsection{Precision doubling and temporary widths}

Suppose $x=X\bmod w^l$, starting at $l=1$, $x=0$. Extend $x$ by zeros
and compute modulo $w^{2l}$:
\begin{align}
 b_x&=f+J(x,x)-x, &D_x z&=J(x,z)+J(z,x),\notag\\
 v&=\left(\sum_{i=0}^{2l-1}D_x^i\right)b_x,
 &x'&=x+v .\label{eq:newton}
\end{align}
The matrix $D_x$ has zero constant term, so $D_x^{2l}=0$ in this
ring and $(I-D_x)v=b_x$. Since $b_x$ is divisible by $w^l$, so is $v$.
The remaining residual is $J(v,v)$, which vanishes modulo $w^{2l}$.
This proves the doubling by uniqueness. Before eliminating $A$ in
\eqref{eq:rawsystem}, the same short geometric sum need not be an
inverse, even on a chain of identities. Each round uses
\eqref{eq:doubling} over truncated polynomials, with $D_x$ in place of
$A$. There are $\log_2 M$ rounds.

We record the intermediate size bounds, since arithmetic depth by itself
does not control bit depth. If $d$ and the barred arrays have entries of
at most $b$ bits in absolute value, the entries and intermediate partial
sums in \eqref{eq:intgeom} through index $t$ have
$O(t(b+\log(m+2)))$ bits. In fact each entry is a sum of at most
$t(m+1)^t$ products of at most $t$ entries or factors $d$. The bound
also holds for those products and sums with absolute values. Thus
$\Lambda,g,J,f$ have polynomial bit length, including the powers in
\eqref{eq:integer}. Let $H$ bound these lengths and put
$H_1=H+\lceil\log_2(mM+2)\rceil$.

Expanding the coefficient $[w^k]X_i$ in \eqref{eq:integer} gives ordered
full binary trees. Each leaf supplies an $f$ coefficient of positive
degree, the leaf degrees sum to $k$, and each internal vertex supplies a
$J$ entry. A tree has at most $2k-1$ vertices. Its shape can be encoded by
the leaf/internal flags in preorder; labels for coordinates and orders
require $O(\log(mM+2))$ bits per vertex. Hence there are at most
$(mM+2)^{O(k)}$ terms, each of at most $(2k-1)H$ bits. The coefficient
therefore has $O(kH_1)$ bits.

At the beginning of every round we have these exact low coefficients
with zero padding. The arrays $b_x,D_x$ have entries of $O(M H_1)$ bits,
including partial sums. Multiplying two polynomial matrices modulo
$w^{2l}$ adds their maximum coefficient lengths and $O(\log(mM+2))$
bits, by counting summands in a convolution entry. For the powers and
geometric sums in \eqref{eq:newton} there are at most $2M$ factors in
any product, including the final vector. Thus $O(M^2 H_1)$ bits suffice
even for intermediate results. This temporary bound is not iterated
across rounds: each new round again starts with an exact truncation.

Finally the desired truncated value before rounding at a node is its old
value plus the corresponding coordinates of
\begin{equation}\label{eq:backscale}
         \Lambda\sum_{k=1}^{M-1}\frac{[w^k]X}{(8\Lambda^2)^k} .
\end{equation}
Use the common denominator $(8\Lambda^2)^{M-1}$, with a dyadic factor
for the old coordinates. Its bit length and those of the numerators are
again polynomial. All bounds in this section are worst-case bounds in
the size parameters and the chosen precision; they permit fixed circuit
widths independent of the numerical input.

\section{Uniform bit circuits and deterministic space}\label{sec:uniformity}

Let $L_0$ denote $L+2$ in Theorem~\ref{th:boolean} and $P+N+2$ in
Theorem~\ref{th:mixed}. The array dimensions, indices, iteration counts and
operand \emph{bit lengths} in the preceding algorithms are bounded by
fixed powers of $L_0$. The magnitudes of the scale and the common
denominators need not be polynomial. We give the implementation details
to distinguish bit depth from arithmetic depth and from the space used
by an evaluator.

\subsection{Arithmetic and rounding}

Use signed binary words padded to fixed polynomial widths. An addition
uses the composition of the carry maps $c\mapsto g\lor(p\land c)$ of
successive intervals, where $g,p$ are their generate and propagate bits.
Build a balanced tree for each prefix. This takes $O(\log L_0)$ depth
and polynomial size. Comparison and subtraction use the same operations.
For multiplication, sum shifted partial products with a balanced tree of
additions. A sum of polynomially many products, including a coordinate of
a matrix product or a truncated convolution, takes $O(\log^2 L_0)$ depth.
Use double width for an individual product and truncate only where the
width bound proves that discarded bits are redundant. Balanced product
trees, powers by repeated squaring, and geometric sums by doubling take
$O(\log^3 L_0)$ depth. In particular the powers $9^j,8^j$ are generated
by bit circuits and not placed in the wiring description as advice.

Here is an explicit integer division for use in rounding. Take
$0\le a<2^W$, $1\le b<2^W$, let $s$ be the bit length of $b$, and take
the least power of two $l>W$. With $z=2^s-b$ compute
\[
        q=\left\lfloor
          \frac{a\sum_{i=0}^{l-1} z^i 2^{s(l-1-i)}}{2^{sl}}
        \right\rfloor .
\]
Before flooring, this differs from $a/b$ by a deficit of
$(a/b)(z/2^s)^l<1$, since $0\le z/2^s\le1/2$. Increment $q$ if
$(q+1)b\le a$ to get the exact quotient rounded down. For nearest rounding
increment the resulting quotient if twice the remainder is at least $b$.
Apply this to the absolute value after multiplication by the grid
denominator and restore the sign. The powers can be built independently
by product trees with $O(W^2)$ temporary bits. One can run all $W$
choices of $s$ in parallel and select by the leading bit, substituting a
valid dummy divisor in inactive cases. Binary shifts with variable amounts
are implemented by the same type of selection. These constructions have
polynomial size and polylogarithmic depth.

\subsection{From descriptions to one circuit family}

For topological records, compare every input occurrence with all possible
earlier output ports using binary equality. A balanced selection tree then
reads a designated entry, or builds an array row by masking coefficients
according to those equalities. For the ordinary ordered list on named
wires, test each earlier record for writing the wire and in parallel test
that no intervening record writes it. If there is no preceding write,
use its initial bit. A query at a specified time is treated in exactly the
same way. An explicit wire permutation can first be expanded into one
pass-through per destination with distinct predecessors, using at most a
polynomial expansion in the description length and no extra comparisons.
One may keep these nodes as linear identities. For a syntactic chain of
aliases one can instead compose its predecessor map with itself repeatedly,
stopping at genuine ports by giving them self-loops; $O(\log L_0)$
parallel compositions suffice. For the mixed grammar, rearrangement is
by port indices, and any explicit pass-through records count toward $P$.

Descriptions can be checked in parallel for index ranges, type agreement,
forward order, unique consumption including within a single operation,
distinct packing labels, and bijectivity of each permutation table.
Pairwise comparisons and balanced Boolean operations suffice, with a sum
for checking the comparison count against $s$. Invalid descriptions may
be replaced by a fixed valid dummy instance before arithmetic and assigned
a reject flag. Unused records and inactive arithmetic branches use valid
dummy sources or coefficients such as $0/1$. In particular an unused
denominator never makes the common product zero. A repeated load of an
external input creates a separate port, not a violation of this test.

Allocate a constant number of arithmetic rows per record. In the mixed
construction allocate $N$ coordinate positions per row, using padding for
scalars. The required coordinate formulas depend only on a record, a
bounded local substep, a parent index, and the earlier stage's numerical
bits. An atom permutation is applied by selecting, for each coordinate,
the source with the specified image. The $N!$ possible tables are not
enumerated. In particular the computation of the initial values,
\eqref{eq:weight}, and the coefficients of \eqref{eq:rawsystem} uses
selectors on input bits or on the preceding stage. The actual Boolean
wiring does not depend on their answers. The final rational tests in
Section~\ref{sec:decode} use dot products, the inverse formula, and
cross multiplication with positive denominators.

The scalar algorithm has $O(\log L_0)$ successive series orders per
stage. The geometric sum \eqref{eq:doubling} is computed just once per
stage in depth $O(\log^3 L_0)$. Thereafter each order costs only
$O(\log^2 L_0)$ for the convolution and a matrix-vector product. In the matrix
algorithm there are $O(\log L_0)$ levels in \eqref{eq:intgeom}, then
$O(\log M)$ rounds of \eqref{eq:newton} with $O(\log M)$ polynomial
matrix product levels each. Together with the arithmetic above, the
following bit depths suffice:
\begin{equation}\label{eq:depth}
            O((1+h)\log^3 L_0)\quad\text{for scalars},\qquad
            O((1+h)\log^4 L_0)\quad\text{for mixed networks}.
\end{equation}
The arrays have a fixed number of indices, each polynomially bounded.
Their products use polynomially many terms, not explicit expansions into
trees of monomials. All the balanced trees and all the stages occupy only
polynomial size, reusing previous Boolean gates wherever a bit is an input
to several gates.

For clarity, the generator is a deterministic logspace machine producing
gate types and predecessor indices from size parameters and gate numbers.
Use a fixed tuple of indices: stage, local formula, row, coordinate,
series order, matrix or tensor indices, outer and inner doubling levels,
kind of arithmetic operation, tree level and position, bit and Boolean
subgate. Each field takes $O(\log L_0)$ bits. Pad balanced trees to powers
of two, with neutral terms. Predecessor addresses then involve only short
index computations, such as doubling, halving and offsets. A product
or sum of a given number of terms is a regular tree with a level and a
position, not a separately stored path for each level of doubling.
Size parameters, including the integer cube root in \eqref{eq:params},
can be found by short counters and integer comparisons. Fixed polynomial
upper bounds for the bit lengths suffice; the generator never stores
an arithmetic operand. This also explains why $s$ in the parameterized
claim is a supplied \emph{capacity}: circuit depth is fixed before the
description bits are read.

\subsection{Workspace and the scope of the result}

A deterministic machine evaluates one requested Boolean gate by depth-first
recursion, recomputing shared subcircuits. A stack frame need only retain
the branch, evaluation status, and one child bit. To recover a gate number
one can replay the branch choices from the root using two short gate
numbers and the uniform generator. An input bit is read by rescanning the
read-only input. Hence the stack and scratch space cost the bit depth plus
$O(\log L_0)$ bits. Storing a short gate number per frame instead would
only add a logarithmic factor. Multiple output bits or earlier port values
can be recomputed one at a time. This proves the space bounds and, with
\eqref{eq:params} and \eqref{eq:depth}, completes both theorems.

If description bits are supplied by a separate static generator using
$U$ work bits, its workspace is added once: it returns a bit and releases
its scratch space before recursion continues. Such a generator must not
call back into the ongoing evaluation. Its Boolean depth, if relevant,
must be charged separately. Here is a related consequence for actual
machine histories that makes this qualification explicit.

\begin{corollary}[Verifiable descriptions]\label{cor:history}
Fix a deterministic machine with a constant number of work tapes, fixed
alphabets and read-only input of length $n$, and a clock $T=n^k$ with
fixed $k\ge1$. Suppose that given the input and a $p$-bit string, a
fixed $U$-space procedure supplies by index a static network with $O(T)$
records over a fixed alphabet as above and a proposed schedule for the
$T$ steps. Suppose its ports describe the contents of the work cells:
cells start blank, keep their values until written, and are then given by
the named write ports. The schedule specifies the head positions, control
and write ports at every step. Assume some string gives a legal network
and a history agreeing with the machine from its initial configuration.
For supplied bounds $p,U\le T^{O(1)}$, any bit of the true history can
be recovered in
\[
                  O(p+U+(1+T^{1/3})\log^{O(1)}(T+2))
\]
work bits. No depth bound for the enumeration of strings is asserted.
\end{corollary}

\begin{proof}
Enumerate the strings with a $p$-bit counter. Check each static description
and all proposed addresses by rescanning, rejecting illegal trials. A
bit query to the generator may be capped at the number of configurations
within its space bound, since a repeated deterministic configuration
cannot lead to a first halt. This counter has $O(U+p+\log(T+2))$ bits.
Before the first step check the initial control, every initial head
position, the input endmarkers and the blank initial work tapes against
the prescribed initial configuration. At each step locate the previous write to each scanned cell by a rescan
of the same schedule; if none, use the initial blank. Read the input by
its proposed head position. Compute the needed port bits by the theorem,
without entering the verifier recursively. Check the finite transition
rule, including every write, control update, head movement and the
convention of freezing after halt. A first disagreement with the true
history would fail one of these tests. Conversely the promised string
passes. Retain any passing string and regenerate the desired bit. Only
one generator call and one evaluation stack need be charged at a time.
\end{proof}

The hypothesis on the description is substantive. Give each Boolean or
plane wire its undirected cover-graph distance and use the sum distance
on tuples. Moving one input upward by a cover moves all meet and join
outputs weakly upward and increases their total rank by exactly one:
the sum of the ranks of meet and join equals the sum of the input ranks,
as is checked directly for comparable elements and distinct atoms. The
pack and split operations are likewise monotone and preserve total rank.
Thus these gates do not increase distance on adjacent tuples, hence on
any tuples by a shortest path. Dualities and permutations are isometries;
discarding and adjoining a common constant are nonexpansive. Consequently
no such network can turn a single internal bit into two independent live
copies, even with plane auxiliaries initialized independently of that bit:
the map $x\mapsto(x,x)$ doubles distance. This argument does not restrict
multiple loads of a common external input. For general machines a
description reporting all writes can cost order $T$ bits. For comparison,
Williams \cite[Theorem 1.1, PDF p.~2]{Williams} gives a general deterministic
simulation in $O(\sqrt{T\log T})$ space for $T\ge n$. Our bounds do not
improve that general simulation or establish a separation of complexity
classes.

\section{A limitation of the numerical representations}\label{sec:example}

With a common scale and the specified readout, the two encodings
can require $\log R$ of cube-root order even for a fixed output and
exact real arithmetic. Starting at scale one, an algorithm that increases
the scale by at most a fixed factor per stage therefore needs at least
that order of stages to meet the scale requirement.

\begin{proposition}\label{prop:pressure}
For every integer $d\ge2$ there is a network of
$s=16+\sum_{k=1}^d k^2$ comparisons on $2d+17$ initially true Boolean
wires with a designated final port such that,
for every $1<R\le2^{d-1}$, the exact value of that port is less than one
under either \eqref{eq:scalar} or the Boolean instance of
\eqref{eq:correct}. Its Boolean value is true. The same construction
with all plane inputs equal to $\top$ gives a multiple $xI$, $x<1$, under
the matrix representation.
\end{proposition}

\begin{proof}
On multiples of the identity the corrected join and meet have scalar
values $F_{2/3}(X+Y)$ and $F_{1/3}(XY/(X+Y))$, respectively, where
\[
                F_c(H)=\frac{H+1/R}{1+c(H+1/R)/R}.
\]
For either representation call the two outputs $O,I_{\rm m}$. They are
increasing in their two inputs and send $(0,R]^2$ into $(0,R]$: check
the upper bound at $(R,R)$. In both cases
\begin{equation}\label{eq:transport}
       O\le X+Y+1/R,\qquad I_{\rm m}\le\max(X,Y)/2+1/R .
\end{equation}

Place one wire at station zero on the integer line. In phase
$k=1,\ldots,d$ add two fresh wires at zero, each of value $R$. In layer
$j=0,\ldots,2k-2$ put $r=\min(j,2k-2-j)$. Each station
$-r,-r+2,\ldots,r$ compares two of its wires, sending the join one step
left and the meet one step right. Always use the same deterministic rule
for choosing the pair, independent of numerical values. All wires can be
initialized at the start and held idle until needed.

Before the two additions in phase $k$ there is one wire per station in
$[-k+1,k-1]$. Indeed, a nonzero participating station $i$ makes its
$(l+1)$-st comparison in layer $|i|+2l$. Its inner neighbor has then
compared $l+1$ times and its outer neighbor $l$ times, so it has
$1+(l+1)+l-2l=2$ wires. At zero the two neighbors have each compared $l$
times before layer $2l$, leaving three wires. Station $i$ participates
$(k-|i|)_+$ times. Taking the sum of the two neighboring counts minus
twice this count gives the net change from comparisons: $-2$ at zero,
$+1$ at $\pm k$ and zero elsewhere. This proves the phase invariant.
Phase $k$ uses $k^2$ comparisons.

Consider the maximum of $2^i X$ over wires of value $X$ at stations $i$.
By \eqref{eq:transport} a layer of radius $r$ increases this maximum by
at most $2^{r+1}/R$. Fresh wires contribute $R$. The sum of $2^r$ in
phase $k$ is $3\cdot2^{k-1}-2$. Therefore the final station-$d$ value $x$
satisfies
\[
              x\le R2^{-d}+\frac{6-(4d+6)2^{-d}}{R}.
\]
This is strictly less than one whenever $12\le R\le2^{d-1}$.

For the smaller scales use sixteen additional true wires in a complete
binary tree of four meet levels, leaving the joins idle. Call the root
value $z$. Put $f(t)=I_{\rm m}(t,t)$. For
both representations $0\le f'(t)\le1/2$, and
\[
  1-f(1)=
  \begin{cases}
     (R-1)/(2R),&\text{for \eqref{eq:scalar}},\\[2pt]
     \displaystyle\frac{(3R-2)(R-1)}{6R^2(1+(1/2+1/R)/(3R))},
                             &\text{for \eqref{eq:correct}}.
  \end{cases}
\]
For $1<R\le12$ both are at least $(R-1)/27$. For the second expression
this is equivalent to $6R^2-80R+56\le0$, which follows by convexity and
the endpoint values. Once an iterate is below one all later iterates
stay below one. Otherwise, while $t\ge1$,
$f(t)-1\le(t-1)/2-(R-1)/27$. If the first three iterates of $R$ are
at least one, the fourth therefore satisfies
\[
      z-1\le(R-1)\left(\frac1{16}-\frac{1+1/2+1/4+1/8}{27}\right)
           =-(R-1)/144<0.
\]
Finally compare $x,z$ and designate their meet. For every scale in the
claimed interval one input is below one and the other is at most $R$.
By monotonicity it suffices to check $I_{\rm m}(1,R)<1$. With
$V=R/(R+1)+1/R$, direct substitution gives
\[
  1-I_{\rm m}(1,R)=
  \begin{cases}
     (R-1)/(2R(R+1)),&\text{for \eqref{eq:scalar}},\\[2pt]
     (1-1/R)^2/((R+1)(3+V/R)),&\text{for \eqref{eq:correct}}.
  \end{cases}
\]
Both are positive. The tree and final comparison add just sixteen
comparisons; the designated port and all choices of wires are fixed
independently of $R$.
\end{proof}

The readout \eqref{eq:decode} of $xI$ with $x<1$ is below $I/2$ and
cannot pass the test for $\top$. Thus for these representations the
worst-case necessary $\log R$ to guarantee the specified readout is
$\Omega(s^{1/3})$ along this family, matching the order of
\eqref{eq:params}. This is not a lower bound on the depth or workspace
of arbitrary algorithms for the comparator circuit value problem.

\end{document}